\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{bookmarksdepth=2,pdftitle={Higher Theories and the Algebra of Logoi},
  pdfauthor={Zhenyu Sun}}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\Spc}{\mathcal S}
\newcommand{\cat}{\mathsf{Cat}}
\newcommand{\Cat}{\mathsf{Cat}_{\V}}
\newcommand{\Lex}{\mathsf{Lex}}
\newcommand{\Coc}{\mathsf{Coc}}
\newcommand{\Log}{\mathsf{Log}}
\newcommand{\Gr}{\mathsf{Log}^{\mathrm{pr}}_{\U}}
\newcommand{\PrL}{\mathsf{Pr}^{L}_{\U}}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\J}{\mathcal J}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\lex}{\mathrm{lex}}
\newcommand{\cc}{\mathrm{cc}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\oo}{\infty}
\newcommand{\prsh}{\mathcal P}
\newcommand{\hP}{\prsh_{\U}}
\newcommand{\vP}{\prsh_{\V}}
\newcommand{\simeqar}{\xrightarrow{\ \sim\ }}
\newcommand{\into}{\hookrightarrow}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Cart}{Cart}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Alg}{Alg}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator*{\colim}{colim}

\title{Higher Theories and the Algebra of Logoi}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A logos is an $\infty$-category with finite limits and small colimits
satisfying descent. We allow its mapping spaces to be large.
Write $\kappa$ for the cardinality of the small universe and test
accessibility in a larger universe. Both the category of logoi
and the category of categories with small colimits have least
accessibility rank $\kappa$. At every smaller infinite regular rank,
deleting coordinates from a product rules out every compact object
except the initial one. At rank $\kappa$ the compact objects are
the Grothendieck logoi and the presentable categories, respectively,
relative to the small universe.

The monad for logoi over cocomplete categories preserves all
filtered colimits. Over finitely complete categories the least
infinite regular rank of preservation is $\kappa$. We prove
the monadicity over categories announced by Anel and deduce
both relative monadicity statements. The key step transfers
descent along a functor preserving finite limits and small colimits
whose section need only be a functor of underlying categories.
\end{abstract}

\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{The two sizes of a theory}\label{sec:intro}

Let $I$ be a set in the larger universe. Consider the category
of families $(X_i)_{i\in I}$ of small spaces.
Finite limits, small colimits and descent for colimits can all be
checked one coordinate at a time. None of these tests detects the
size of $I$. Generation under small colimits does.

The support of a family is the set of indices at which it is
nonempty. The support of a colimit is the union of the supports
of its terms, since a nonempty space admits no map to the empty
space. For each $i$, let $\delta_i$ have a point at $i$ and the
empty space elsewhere. To generate $\delta_i$ we need a generator
of support $\{i\}$. Conversely, if $I$ is small, the $\delta_i$
generate. Take the colimit of the constant family $\delta_i$ over
the space $X_i$, then take the coproduct over $i$.

Thus the category has a small set of generators under small colimits
exactly when $I$ is small. More generally, how can we tell whether
a category $A$ with these operations has a small presentation?
We will test whether maps out of $A$ preserve filtered colimits
of a specified rank. A second use of products, with coordinates
successively deleted, determines the least rank that works.

\paragraph{Universes.}
All categories are $\oo$-categories. Fix strongly inaccessible cardinals
$\omega<\kappa<\lambda$ and universes $\U=V_\kappa$ and $\V=V_\lambda$.
We call a set \emph{small} if it has cardinality $<\kappa$,
and a category small if it has a model in $\U$. A \emph{large}
category has a model in $\V$. In particular a large category may have large
mapping spaces. We write $\Spc_\U$ and $\Spc_\V$ for the two categories
of spaces. A simplicial set is $\nu$-small if it has fewer than $\nu$
nondegenerate simplices. We use sets of representatives for the shapes
under consideration.

We form categories of large structures in an auxiliary universe.
Unless specified otherwise, presentability, accessibility and Ind
completions of these categories are relative to $\V$. In particular,
an object $A$ of such a category $\D$ is $\kappa$-compact if
$\Map_\D(A,-)$ preserves $\V$-small $\kappa$-filtered colimits.
We call $\D$ $\kappa$-presentable if it is presentable and generated
under these colimits by an essentially $\V$-small subcategory of
$\kappa$-compact objects. Inside a category $C$ presentable relative
to $\U$, the notation $C^\tau$ for $\tau<\kappa$ refers instead to
compactness for $\U$-small $\tau$-filtered diagrams. Such a $C$ is
locally small.

\paragraph{The forgetful functors.}
Write $\Cat$ for the category of large categories. A morphism in
$\Lex$ preserves finite limits, and a morphism in $\Coc$ preserves
small colimits. We use \emph{left exact} and \emph{cocontinuous},
abbreviated $\lex$ and $\cc$, for these two conditions. The objects
in each case are large categories admitting the indicated operations.

A \emph{logos} $E$ has both operations, and its small colimits
satisfy \emph{descent}. This means that for each small diagram
$X:K\to E$ with colimit $X_*$, pullback along the legs induces an equivalence
\begin{equation}\label{eq:descent}
 E_{/X_*}\simeqar\lim_{k\in K^\op} E_{/X_k}.
\end{equation}
Here $K$ ranges over small categories. We also use small simplicial
sets as shapes, passing to the categories they present. Morphisms of
logoi preserve finite limits and small colimits. Forgetting either or
both requirements gives the square
\begin{equation}\label{eq:square}
\begin{tikzcd}[column sep=4.7em,row sep=2.2em]
\Log\arrow[r,"V_c"]\arrow[d,"V_l"'] & \Coc\arrow[d,"U_c"]\\
\Lex\arrow[r,"U_l"'] & \Cat
\end{tikzcd}
\qquad U=U_lV_l=U_cV_c .
\end{equation}

For each vertex $\D$, write $\Fun_\D(A,E)$ for the full subcategory
of $\Fun(A,E)$ on the allowed functors, with all natural transformations.
Its core is $\Map_\D(A,E)$. The monadicity assertions below concern
these mapping spaces. We return to the full functor categories in
Section~\ref{sec:powers}.

A \emph{Grothendieck logos} is a logos presentable relative to $\U$.
By the higher Giraud theorem these are the Grothendieck $\oo$-toposes,
with arrows in the direction of inverse images
\cite[Theorem 6.1.0.6]{HTT}. Write $\Gr$ for their full subcategory
in $\Log$ and $\PrL$ for the category of $\U$-presentable categories
and left adjoints. The adjoint functor theorem identifies $\PrL$
with a full subcategory of $\Coc$ \cite[Corollary 5.5.2.9]{HTT}.
We take all such subcategories to be replete.

\begin{theorem}[Structure and size]\label{thm:main}
Each structured vertex $\D$ of \eqref{eq:square} is
$\kappa$-presentable and is the category of models in $\Spc_\V$ of
a $\V$-small limit sketch with $\kappa$-small cones. Its compact
objects at rank $\kappa$ and its initial object are
\[
\renewcommand{\arraystretch}{1.18}
\begin{array}{c|c|c}
\D & \D^\kappa & \text{initial object of }\D\\ \hline
\Lex & \cat_{\U}^{\lex} & \one\\
\Coc & \PrL & \one\\
\Log & \Gr & \Spc_{\U}
\end{array}
\]
Here $\cat_\U^\lex$ denotes the small finitely complete categories
and left exact functors, and $\one$ denotes the terminal category.
These compact objects are precisely the classifiers of small
presentations in the sense of Section~\ref{sec:class}.
Inclusion and restricted Yoneda induce equivalences
\begin{equation}\label{eq:main}
 \Ind_\kappa^{\V}(\D^\kappa)\simeq\D
 \simeq\Fun^{\lim_{<\kappa}}\bigl((\D^\kappa)^\op,\Spc_{\V}\bigr).
\end{equation}
The functors on the right preserve $\kappa$-small limits. The
forgetful functor $\D\to\Cat$ creates $\V$-small limits and
$\kappa$-filtered colimits.

For $\D=\Coc$ or $\Log$ and each infinite regular $\mu<\kappa$, the
only $\mu$-compact object up to equivalence is the initial object.
Thus $\kappa$ is the least infinite regular accessibility rank of
both categories. For $\Lex$ the least rank is $\omega$. Its
$\omega$-compact objects are precisely the retracts of classifiers of
finite simplicial presentations, that is, finite simplicial sets
with finitely many vertices and squares marked as in
Section~\ref{sec:finite}.
\end{theorem}

\begin{theorem}[Relative monadicity]\label{thm:beck}
The four edges of \eqref{eq:square} and $U$ are monadic, with
$\kappa$-accessible monads. Both $V_l$ and $V_c$ create $\V$-small
limits and $\kappa$-filtered colimits. The adjunction for $V_c$
restricts to a monadic adjunction between $\PrL$ and $\Gr$.
\end{theorem}

The least rank depends on which structure we forget. The monad on $\Lex$
that freely adds small colimits with descent needs the full rank
$\kappa$. The monad on $\Coc$ that freely adds finite limits with
descent preserves every filtered colimit. Thus even a monad with
this preservation property can have a category of algebras with no
noninitial $\omega$-compact objects. Proposition~\ref{prop:five}
computes the least preservation rank for each of the five monads.

\paragraph{Two uses of a sketch.}
A model of the sketch in Section~\ref{sec:marks} is a whole structured
category. The sketch marks the universal cones in its complete Segal
space. The marks let us check directly that the forgetful functors
create $\kappa$-filtered colimits. In Section~\ref{sec:class} we
instead mark diagrams in a small category $A$. A model is now a
functor from $A$ to a structured category $E$. We construct a
classifier $B$ and use the first sketch to show that maps out of $B$
commute with $\kappa$-filtered colimits. Section~\ref{sec:ind} proves the converse.

The lower bound in Section~\ref{sec:rank} uses no presentation.
It follows from a diagram of projections whose colimit is the
terminal category. For monadicity, the difficulty is that a section on
underlying categories may fail to preserve pullbacks. Section~\ref{sec:split}
uses a small presentation for a single descent diagram to overcome
this difficulty. Section~\ref{sec:theories} identifies the free
functors and the arities of the five monads.

\paragraph{Earlier work.}
At the 2019 HoTT summer school, Anel asked for a notion of
higher theory encompassing $\Lex$, $\Coc$ and $\Log$ \cite{HoTT}. His HoTTEST slides
\cite[slides 67, 71 and 74]{Anel} state filtered generation by
Grothendieck logoi, monadicity over categories and the free
construction. Uemura formulates the two-universe presentability and
compactness assertions as exercises with hints
\cite[0006 and 004Z]{Uemura}. The underlying $(\oo,1)$-category of his
$\mathsf{LexCocomp}(\U,\V)$ is our $\Log$. His logoses are our
Grothendieck logoi.
Stefanich identifies the
$\kappa$-compact objects of $\Coc$ and proves that they generate
\cite[Proposition 5.1.4]{Stefanich}. Nguyen and Uemura give the finite
accessibility results for categories and finitely complete
categories \cite[Examples 2.5 and 2.8]{NU}. In
Proposition~\ref{prop:lexsmall} we describe the compact objects of
$\Lex$ at each infinite regular rank up to $\kappa$ by marked
simplicial sets and retracts.

For the relation between limit sketches and presentability see
\cite[Section 5]{CGM}. In the Grothendieck case, Anel and Lejay
describe free logoi and presentations \cite[Propositions 2.5 and 2.6]{AL},
and Di Liberti and Meadows characterize prestacks admitting
a classifying topos as those presented by small geometric sketches
\cite[Definition 7.10 and Theorems 7.14 and 7.17]{DM}. Stenzel constructs a free topos on a
higher geometric category \cite[Section 7]{Stenzel}.
Maruyama's geometric universes allow large mapping spaces
\cite[Definition 12]{Mar}. His reconstruction and small presentation
theorems use descent and localization to pass between geometric
type theories and Grothendieck logoi
\cite[Lemma 37 and Theorems 38 and 45]{Mar}. Here we mark cones
directly in a small category of compact generators. This makes
the size of the presentation visible in the mapping space out
of its classifier.

Abell\'an and Blom prove monadicity for $U_c$ and $U_l$
\cite[Examples 9.4 and 9.7]{AB}. They also prove monadicity for
$\Gr\to\PrL$ and oplax idempotence of its monad
\cite[Theorems B and 11.8]{AB}. We give a common proof of
Theorem~\ref{thm:beck} on the large categories. The extra step for
$U$ is to transfer descent through a split realization before
restricting to compact objects. Proposition~\ref{prop:adj} identifies
the adjunction on underlying categories for every logos.
For the filtered-colimit assertion, the compact case follows from
Lurie's theorem on filtered limits of topoi
\cite[Theorem 6.3.3.1]{HTT}, as anticipated in \cite{Campion}.
We pass to all logoi by approximating whole diagrams of logoi by
diagrams of Grothendieck logoi. Hoyois's suspension tower \cite{Hoyois} shows that forgetting
a presentable category to its underlying category can destroy a
filtered colimit. The projections in Lemma~\ref{lem:deleting}
test maps out of every object at every infinite regular rank
below $\kappa$.

\section{Limit sketches for structured categories}\label{sec:marks}

Isaev's model structure on marked simplicial sets marks all
limiting cones of the prescribed shapes and detects preservation
on components of mapping spaces
\cite[Lemma 3.4 and Proposition 4.1]{Isaev}. We work with complete
Segal spaces. Marking the entire space of universal cones lets us
express preservation by limits of bounded size without choosing
individual cones.
To express descent in the same language
we first replace the equivalence of slice categories by two tests
on cones.

\subsection{The descent test}
Suppose $E$ admits finite limits and small colimits. A natural
transformation is \emph{cartesian} if each of its naturality squares
is a pullback. We call a map of cocones a \emph{prism}. We use the
following form of the van Kampen criterion
\cite[Corollary 7.7.2.23]{Ker}.

\begin{lemma}\label{lem:prism}
For a small simplicial set $K$, consider $p:\overline Y\to\overline X$ in
$\Fun(K^{\triangleright},E)$, with $\overline X$ a colimit cocone and
$p|_K$ cartesian. Equation \eqref{eq:descent} for all small diagrams is
equivalent to requiring in every such prism that
\begin{equation}\label{eq:prism}
 \overline Y\text{ is a colimit cocone}\quad\Longleftrightarrow\quad
 p\text{ is cartesian}.
\end{equation}
\end{lemma}
\begin{proof}
We may replace $K$ by a small quasicategory $K'$ obtained by
filling inner horns. Restriction gives an equivalence of diagram
categories. The same holds for cocones and their arrows, since
adjoining a cone and taking a product with $\Delta^1$ preserve
these categorical equivalences. The replacement adds no vertices.
New edges arise only as composites, and pullback squares paste.
Thus the cartesian condition can still be tested on the original
edges, including the legs in the case of a cocone.

Pull the codomain fibration $\Fun([1],E)\to E$ back along
$X=\overline X|_K$. Its cartesian sections compute the limit in
\eqref{eq:descent} by straightening. They form the category
$\Cart(X)$ of cartesian families over $X$, with all maps over $X$. Pullback
$R:E_{/X_*}\to\Cart(X)$ has left adjoint $L$ given by
taking the colimit of the total objects over $X_*$. Indeed, a map of this
colimit to $Z$
over $X_*$ is the same as a compatible family of maps to
$Z\times_{X_*}X_k$ over $X_k$. The implication from right to left in
\eqref{eq:prism} says that the counit $LRZ\to Z$ is invertible.
The other implication, applied to the colimit of a cartesian family,
says that the unit $Y\to RLY$ is invertible. Conversely these two
conditions give the two implications, by uniqueness of pullbacks and
colimit cocones. This also treats the empty shape.
\end{proof}

In a logos, base change along any map to the vertex of a small
colimit cocone again gives a colimit cocone. We will use this consequence
of the right-to-left implication separately from the converse.

\subsection{The indexing category and its tests}
Let $X$ be a simplicial space. For a simplicial set $B$ write
\[
 X[B]=\lim_{([n],\sigma)\in(\Delta/B)^\op}X_n,
 \qquad \sigma:\Delta^n\longrightarrow B .
\]
This is the space of maps to $X$ from $B$ regarded as a levelwise
discrete simplicial space. Indeed, the representables indexed by
$\Delta/B$ have homotopy colimit $B$. In degree $m$, the category of
factorizations of any given $m$-simplex has the identity factorization
as an initial object.

We require the Segal maps
$X_n\to X_1\times_{X_0}\cdots\times_{X_0} X_1$ for $n\ge 2$ and
the completeness map $X[N\mathcal I]\to X_0$ to be equivalences.
Here $\mathcal I$ is the walking isomorphism and we evaluate at one
endpoint. If $C$ is the category presented by this complete Segal
space, the comparison with quasicategories
\cite[4.9--4.11]{JT} gives
\[
 X[B]\simeq\Fun(B,C)^\simeq .
\]
For small $B$ the category $\Delta/B$ is small even with all
degeneracies included.

Choose one test for each required shape up to isomorphism. For limits use the
empty shape
and the cospan. These suffice by duality and
\cite[Corollaries 4.4.2.4--5]{HTT}. For colimits use all small simplicial
sets. There may be $\kappa$ tests, but they form a $\V$-small
set and each individual test has size $<\kappa$. For each test $a$ write
$K_a$ for its shape and $B_a$ for
$K_a^{\triangleleft}$ or $K_a^{\triangleright}$, as appropriate.
Form an ordinary category $\J$ from $\Delta$ by adjoining one object
$m_a$ per test with
\[
 \J([n],m_a)=(B_a)_n.
\]
Composition is given by the simplicial operators, and the new objects
have no outgoing nonidentity maps. A presheaf of $\V$-spaces on $\J$ amounts
to a simplicial space
$X$ together with a space $M_a$ at each $m_a$ and maps
\begin{equation}\label{eq:marks}
 M_a\longrightarrow X[B_a].
\end{equation}
Indeed $N\J$ is obtained by attaching the cones on $N(\Delta/B_a)$ to
$N\Delta$ along the forgetful maps. A chain entering $m_a$ is determined
by its prefix in $\Delta$ and the simplex labeling its last nonidentity
arrow. The base inclusions into these cones are monomorphisms. Thus
the pushout computes the homotopy pushout in the left proper Joyal
model structure, since every object is cofibrant. After passage to opposites
the added data are exactly cones over the simplex diagrams.
For each vertex we adjoin only the marks for its operations.

\subsection{Recognizing a universal cone}
Fix a limit test, omit the index $a$, and put
\[
 B=X[K],\qquad Z=X[K^{\triangleleft}],\qquad
 H=X[\Delta^1\times K^{\triangleleft}]
       \times_{X[\Delta^1\times K]} B .
\]
Here $B$ is the space of diagrams, $Z$ is the space of cones, and
the last factor in $H$ restricts the arrows of cones to those lying
over identity transformations. The two ends give
$s,t:H\rightrightarrows Z$. Impose the equivalences
\begin{equation}\label{eq:limtest}
 M\longrightarrow B,\qquad
 H\times_{t,Z} M \xrightarrow{(s,\mathrm{pr}_2)} Z\times_B M .
\end{equation}
For a cocone use $K^{\triangleright}$ and interchange $s$ and $t$.
All fiber products here and below are homotopy fiber products.

\begin{lemma}\label{lem:mark}
For fixed $C$ the space of marks satisfying \eqref{eq:limtest} is empty
or contractible. It is nonempty precisely when $C$ admits limits of
the given shape. A functor lifts to a map of marked objects exactly
when it preserves these limits, and then the space of lifts is contractible.
The dual statements hold for colimits.
\end{lemma}
\begin{proof}
Over $d:K\to C$ the spaces $Z$ and $H$ give the core of the cone category
and the core of its arrow category, respectively. Indeed restriction from
$K^{\triangleleft}$
to $K$ is an isofibration of diagram categories
\cite[Corollary 4.4.5.3]{Ker}. Its fiber computes the cone category.
To see this, replace $\Delta^0\star K$ by the fat join
$\Delta^0\diamond K$ over $K$. This gives the fat slice and both
comparisons are categorical equivalences by the duals of
\cite[Propositions 4.2.1.2 and 4.2.1.5]{HTT}. Taking arrow categories
and cores preserves these pullbacks. More explicitly, for
$\mathrm{Cone}(d)=\Fun(K^{\triangleleft},C)
\times_{\Fun(K,C)}\{d\}$ we have
\[
 H\times_B\{d\}\simeq\Fun([1],\mathrm{Cone}(d))^\simeq .
\]
The constant arrow at $d$ specifies the base point in the arrow
category of diagrams, including its boundary identifications.
For a cone $z$ and a marked cone $\ell$ over $d$, the second map of
\eqref{eq:limtest} has fiber $\Map_{\mathrm{Cone}(d)}(z,\ell)$.
Here the path between the base diagrams specified in $Z\times_B M$
has been used to transport the two cones to the same fiber. In
particular the arrows tested in $H$ include noninvertible maps of
cones, even though we take the core of the arrow category.
The second test therefore requires each marked cone to be terminal.
Over each diagram the first test supplies a contractible
space of marks. The map from this space to the space of terminal
cones is an equivalence, since the latter is now nonempty and
contractible. Thus $M$ over $Z$ is precisely the union of components
consisting of limiting cones.
Conversely that union satisfies both tests. Factoring through a union
of components is a property with contractible choices, which proves
the assertion on maps as well.
\end{proof}

\subsection{Imposing descent}
Use both families of marks. The left cone on the cospan is the
square $\Delta^1\times\Delta^1$, so a pullback mark can be tested
on a naturality square. For each small $K$, start with the space
$X[\Delta^1\times K^{\triangleright}]$ of prisms. Pull back the
colimit mark on the target cocone and the pullback mark on each
naturality square over an edge of $K$. Denote this space by $D_K$.

Inside $D_K$ let $A_K$ impose the colimit mark on the source and
let $B_K'$ impose the pullback marks on the squares over the cone
edges. By Lemma~\ref{lem:mark} both are unions of components.
They coincide precisely when both projections
\begin{equation}\label{eq:twomaps}
 A_K\longleftarrow A_K\times_{D_K} B_K'
       \longrightarrow B_K'
\end{equation}
are equivalences. This expresses the two implications of
\eqref{eq:prism} using only small limits of the coordinates.

\begin{proposition}\label{prop:sketch}
For each structured vertex of \eqref{eq:square}, the tests above
present it as the category of models of a $\V$-small limit sketch with
$\kappa$-small cones. The forgetful functors create $\V$-small limits
and $\kappa$-filtered colimits. These are computed pointwise on the
simplicial space and on the marks.
\end{proposition}
\begin{proof}
Put $\vP(\J)=\Fun(\J^\op,\Spc_\V)$. Evaluation at any
object of $\J$ is represented by its Yoneda presheaf. Each test space is
a small limit of evaluations, or an iterated small limit of such
spaces. For example, $X[B]$ is represented by the colimit of
the Yoneda presheaves of $[n]$ indexed by $\Delta/B$. The marked
coordinate $M_a$ is represented by the presheaf of $m_a$.
Consequently it is represented by a $\kappa$-compact presheaf, since
representables are compact and $\kappa$-compact objects are closed under
$\kappa$-small colimits
\cite[Corollary 5.3.4.15]{HTT}.
Yoneda turns each comparison into a map between two such presheaves,
with the direction reversed. There is a $\V$-small set $W$ of these
maps. The models are exactly the objects right orthogonal to $W$.

The representables generate the presheaf category under
$\V$-small colimits. To see generation at rank $\kappa$, write a
presheaf as the colimit of its diagram of representables. The
indexing simplicial set is the $\kappa$-filtered union of its
$\kappa$-small simplicial subsets. The corresponding partial
colimits are $\kappa$-compact and form an essentially $\V$-small
class as the presheaf varies. Their filtered colimit recovers the
presheaf. Indeed, in each degree a filtered union of sets is also
a colimit of spaces. Mapping the union into a complete Segal space
therefore identifies a cocone with a compatible family of cocones
on the subsets, since adjoining a cone vertex commutes with the
filtered union.

The localization at $W$ is accessible. Local objects
are closed under limits and $\kappa$-filtered colimits, the latter by
compactness of the test objects. It follows that the localization is
$\kappa$-presentable \cite[Proposition 5.5.4.15 and Corollary 5.5.7.3]{HTT}.
For a limit sketch in the usual sense, take the opposite of a $\V$-small skeleton
of $\vP(\J)^\kappa$. Mark its $\kappa$-small limit cones and require the
opposites of maps of $W$ to be invertible, using one-object limit tests.
The restricted Yoneda description of $\vP(\J)$ as the $\kappa$-Ind
completion of its $\kappa$-compact objects identifies these models with the
same localization \cite[Corollary 5.3.5.4]{HTT}.

By Lemma~\ref{lem:mark}, the mapping spaces in this localization are
the unions of components of the underlying functor cores consisting
of structure-preserving functors. In particular the category of models has
the required objects and maps. The unmarked Segal and
completeness tests, too, have arity $<\kappa$. Limits and
$\kappa$-filtered colimits therefore agree on underlying categories
with those in $\Cat$.

To see creation, start with the universal cone computed pointwise and
transport its marks to any equivalent underlying cone. Each vertex
has a contractible space of admissible markings, and each map of
the cone has a contractible space of lifts by Lemma~\ref{lem:mark}.
This also accounts for the coherences, since the allowed maps form
unions of components. When one family of marks is already given, the same argument
applies to the remaining family. This proves creation for $V_l$ and $V_c$.
\end{proof}

For categories with specified colimits, compare the presentability
theorem of \cite[Lemma 4.8.4.2]{HA} and the preservation of
$\kappa$-filtered colimits by the forgetful functor in
\cite[Proposition 5.5.7.11]{HTT}. Here the same arity bound
also covers the two descent tests.

All five forgetful functors are accessible and preserve limits.
They have left adjoints by the adjoint functor theorem
\cite[Corollary 5.5.2.9]{HTT}. They are conservative because an
inverse to an equivalence preserves every existing limit and colimit.

\section{What a small presentation classifies}\label{sec:class}

The marks now have a different role. A \emph{small presentation}
$P=(A,R)$ consists of a small category $A$ and a small family $R$
of diagrams in $A$. For $\Lex$ the diagrams are finite cones, for
$\Coc$ they are small cocones, and for $\Log$ both kinds are allowed.
They need have no universal property in $A$. We ask that they become
universal after interpretation in $E$.

Write $\Mod_P(E)$ for the full subcategory of $\Fun(A,E)$ on such
interpretations. A \emph{classifier} is an object $B_P$ of $\D$
with a model $A\to B_P$ along which restriction induces an equivalence
\begin{equation}\label{eq:classifier}
 \Fun_\D(B_P,E)\simeqar\Mod_P(E)
\end{equation}
for every $E\in\D$. Even when $B_P$ is locally small, the mapping spaces of $E$
may be large.

For $\Log$ this is the boundary presentation of
\cite[Section 5.2 and Proposition 32]{Mar} with only limit and
colimit marks. The localization below is the one in
\cite[Definition 36 and Theorem 38]{Mar}, where the comparison
with syntax also gives the universal property for arbitrary
geometric universes. We give a direct proof to isolate the kernel
calculation needed in Lemma~\ref{lem:descq}.

\subsection{Extending a functor from representables}
For small $A$ write $\hP(A)=\Fun(A^\op,\Spc_\U)$ and let $y$ be
the Yoneda embedding. The same construction with $\V$ in place
of $\U$ gives $\vP(A)$.

\begin{lemma}\label{lem:free}
For $E\in\Coc$, restriction gives
$\Fun^\cc(\hP(A),E)\simeq\Fun(A,E)$.
If $A$ has finite limits and $E\in\Log$, it restricts to
\begin{equation}\label{eq:extension}
 \Fun^{\cc,\lex}(\hP(A),E)\simeq\Fun^\lex(A,E).
\end{equation}
\end{lemma}
\begin{proof}
For the first assertion take the closure of the representables
under small colimits inside $\vP(A)$. Every such colimit is small-valued, and
every small-valued
presheaf is the colimit of its small category of elements.
This identifies the closure with $\hP(A)$ and the relative free
cocompletion of \cite[Proposition 5.3.6.2]{HTT}. The extension of $f$
is given by $F(Z)=\colim_{(a,z)\in A/Z} f(a)$, where $A/Z$ is
the small category of elements of $Z$.

For the second assertion we follow the descent argument
of \cite[Lemma 37]{Mar}. Suppose $f$ is left exact. Its extension
$F$ preserves the terminal object since the latter is representable. To check
pullbacks, first take a cospan
$X\to ya\leftarrow Y$. In the slice over $ya$, write the two legs
as small colimits of representable arrows $yb_i\to ya$ and $yc_j\to ya$.
Both $\hP(A)$ and $E$ are logoi, the former by the presheaf
case of the higher Giraud theorem. Small colimits in both are
stable under base change by Lemma~\ref{lem:prism}. Pullbacks over a fixed
base thus preserve colimits
in each variable. Consequently
\[
 F(X\times_{ya} Y)
 \simeq\colim_{i,j} f(b_i\times_a c_j)
 \simeq FX\times_{f(a)} FY .
\]
The point of the representable case is that it also controls
the transition squares in a presentation of an arbitrary base.
Write $Z=\colim_i ya_i$ using its category of elements, and put
$X_i=X\times_Z ya_i$, $Y_i=Y\times_Z ya_i$.
For each transition $i\to j$ the square
$X_i\to X_j$ over $ya_i\to ya_j$ is a pullback over a representable.
Its image under $F$ is a pullback by the first step. The same holds for
$Y$. In presheaves, base change gives $X\simeq\colim_i X_i$ and
$Y\simeq\colim_i Y_i$. Applying $F$ gives two colimit cocones over
the colimit cocone for $FZ$. The left-to-right implication of
\eqref{eq:prism} in $E$ now gives
\[
 FX_i\simeq FX\times_{FZ}f(a_i),\qquad
 FY_i\simeq FY\times_{FZ}f(a_i).
\]
Stability under base change, first in presheaves and then in $E$, gives
\[
 F(X\times_ZY)
 \simeq\colim_i\bigl(FX_i\times_{f(a_i)} FY_i\bigr)
 \simeq FX\times_{FZ} FY.
\]
Conversely, restricting a left exact extension along $y$ gives a
left exact functor because $y$ preserves limits. Thus the two full
subcategories in \eqref{eq:extension} correspond under free
cocompletion.
\end{proof}

\subsection{Adding relations}
Write $QA=A^{\lex}$ for the free finite-limit completion of $A$.
The unit $A\to QA$ is fully faithful, and $QA$ is small for
small $A$, by the dual finite-colimit construction
\cite[Proposition 5.3.6.2]{HTT}.
For $A$ small set
\[
 \Spc[A]=\hP(QA),\qquad j:A\to QA\to\Spc[A].
\]
By freeness of $QA$ and Lemma~\ref{lem:free}, $\Fun_{\Log}(\Spc[A],E)\simeq\Fun(A,E)$.
Since $Q\varnothing\simeq\one$, we obtain $\Spc[\varnothing]\simeq\Spc_{\U}$.

\begin{proposition}\label{prop:class}
Every small presentation has a classifier as in \eqref{eq:classifier}.
For $\Lex$ it is small. For $\Coc$ it is presentable relative to $\U$.
For $\Log$ it is a Grothendieck logos.
\end{proposition}
\begin{proof}
\emph{Finite limits.} Use the dual of the free completion subject to relations
\cite[Proposition 5.3.6.2]{HTT}. In the dual construction one
localizes presheaves on $A^\op$ at the comparison maps of the prescribed
finite cocones and takes the finite-colimit closure of the images of
the representables. This closure is small, since the ambient localization
is locally small and one only takes finite diagrams, iterated through
countably many stages. To check the universal property for a large target,
the construction can equally be made in $\vP(A^\op)$. The localization
there restricts to the one on small presheaves. Indeed, each component of the unit
of the small localization belongs to the strongly saturated class
generated in $\U$ by the comparison maps \cite[Proposition 5.5.4.15]{HTT}.
The inclusion
$\hP(A^\op)\to\vP(A^\op)$ is fully faithful and preserves small
colimits pointwise. Consequently the large reflector inverts that
unit. A small local object remains local, since locality tests
only the specified maps.
Finite colimits of small local objects are computed by reflecting
their presheaf colimits, hence remain the same in either universe.
Thus the two finite closures agree, and their common opposite
has the required universal property for $\Lex$.

\emph{Small colimits.} Localize $\hP(A)$ at the maps
$\colim_k y(a_k)\to y(a_*)$ associated with all marked cocones.
This is an accessible localization relative to $\U$, with kernel the
strongly saturated class generated in $\U$ by the displayed maps
\cite[Proposition 5.5.4.15]{HTT}.
A cocontinuous functor to $E$ inverting these comparisons inverts
their entire small strongly saturated closure. This suffices for
factorization, as we verify below for
both cocomplete cases.

\emph{Logoi.} In $\Spc[A]$ form the small set $R'$ of comparisons
\begin{equation}\label{eq:comp}
 j(a_*)\longrightarrow\lim_k j(a_k),
 \qquad
 \colim_k j(a_k)\longrightarrow j(a_*).
\end{equation}
For a set $S$ of maps write $S^c$ for the \emph{congruence}
it generates, the least strongly saturated class containing $S$ and
stable under base change. The theorem of Anel, Biedermann, Finster,
and Joyal \cite[Proposition 4.2.3 and Theorem 4.3.3]{ABFJ} gives an
accessible left exact localization
\begin{equation}\label{eq:quotient}
 L:\Spc[A]\longrightarrow B_P=\Spc[A]//(R')^c
\end{equation}
whose inverted maps are exactly $(R')^c$. Its target is a Grothendieck
logos. For $F:\Spc[A]\to E$ preserving both structures, the class
$\ker F$ of maps it inverts is strongly saturated and stable under
base change. Indeed it contains all equivalences, has two out of three,
and is closed under pushouts and small colimits of arrows because $F$
preserves small colimits. Pullback stability uses exactness of $F$.
All closure operations here are at the size of $\U$, even when $E$
has large mapping spaces. It follows that $Fj$ is a model precisely when
$R'\subseteq\ker F$, or equivalently $(R')^c\subseteq\ker F$. In particular
$Lj$ is a model.

\emph{Factorization.} In either cocomplete case let $L$ denote the
reflector and $i$ its fully faithful right adjoint. Let $F$ be a cocontinuous
functor from the source of $L$ to $E$, left exact as well in the
geometric case. If $F$ inverts the $L$-equivalences, the unit induces
$F\simeq FiL$. For a small diagram $b$ in the localization we have
\[
 Fi(\colim b)\simeq FiL(\colim ib)
      \simeq F(\colim ib)\simeq \colim Fib .
\]
The last equivalence uses cocontinuity of $F$. Thus $Fi$ is
cocontinuous, although $i$ need not be. In the geometric case $Fi$
is left exact since $F$ is left exact and $i$ is a right adjoint.
On these full subcategories of functors, precomposition with $i$
and with $L$ are inverse by the unit and counit equivalences. This proves
\eqref{eq:classifier}, including transformations, without an adjoint
functor theorem for functors into $E$.
\end{proof}

\begin{remark}\label{rem:slide}
The inclusion $S^c\subseteq\ker F$ used only that $F$ preserves
finite limits and small colimits and inverts $S$. It holds even
before we know whether colimits in the target satisfy descent.
This observation will allow us to prove descent in a quotient.
\end{remark}

\section{Compactness and reconstruction}\label{sec:ind}

We first show that the three classes in the table of
Theorem~\ref{thm:main} admit small presentations. We then exhaust
an arbitrary structure by small pieces of its diagram. This will
also show why a retract enters the proof of the converse.

\subsection{Small presentations and compact classifiers}

\begin{lemma}\label{lem:smallpres}
Every object of $\cat_\U^\lex$, $\PrL$, or $\Gr$ has a small
presentation in the corresponding vertex. Every classifier of a small
presentation is $\kappa$-compact there.
\end{lemma}
\begin{proof}
For a small finitely complete category mark its terminal objects
and pullback squares. The identity functor then exhibits the
category as its own classifier.

For the two cocomplete cases, first let $A$ be any small category
with $\tau$-small colimits, where $\tau<\kappa$ is infinite and
regular. Mark representatives of all such colimit cocones. There
are fewer than $\kappa$ shapes at this fixed $\tau$, and for each
shape fewer than $\kappa$ maps of its cone into a small model of $A$,
by inaccessibility. The local
presheaves for the resulting comparisons are exactly those carrying
$\tau$-small colimits to limits. They form $\Ind_\tau^\U(A)$
\cite[Corollary 5.3.5.4 and Example 5.3.6.8]{HTT}. By the
factorization in Proposition~\ref{prop:class}, restriction gives
\begin{equation}\label{eq:induniv}
 \Fun^\cc(\Ind_\tau^\U(A),E)\simeqar
 \Fun^{\mathrm{colim}_{<\tau}}(A,E),\qquad E\in\Coc .
\end{equation}
The right side consists of the functors preserving $\tau$-small
colimits. The argument places no local size condition on $E$.

Now let $C$ be presentable relative to $\U$. We need a rank at
which the compact generators are closed under finite limits as
well as the colimits used in \eqref{eq:induniv}. Choose an infinite
regular $\rho<\kappa$ for which $C$ is $\rho$-accessible, and an
infinite cardinal $\beta<\kappa$ bounding both $\rho$ and the number
of simplices of a small model of $C^\rho$. Set $\tau=(2^\beta)^+$.
Then $\tau<\kappa$ by inaccessibility, and
\[
 \gamma^\xi\le (2^\beta)^\beta=2^\beta<\tau
       \qquad(\gamma<\tau,\ \xi<\rho).
\]
Thus $\rho\ll\tau$ in the sense of \cite[Definition 5.4.2.8]{HTT},
and $C^\rho$ is essentially $\tau$-small. It follows that $C$
is $\tau$-accessible and $C^\tau$ is closed under existing finite
limits in $C$ \cite[Propositions 5.4.2.11 and 5.4.7.4]{HTT}.
It is closed under $\tau$-small colimits by
\cite[Corollary 5.3.4.15]{HTT}. Taking a small model $A$ of
$C^\tau$ gives $C\simeq\Ind_\tau^\U(A)$, so \eqref{eq:induniv}
presents $C$ in $\Coc$.

If $C\in\Gr$, mark the finite limits of $A$ as well. This gives
a presentation directly on $C^\tau$ (compare the small theory
in \cite[Theorem 45]{Mar}). The restricted nerve
$r:C\to\hP(A)$ is the fully faithful inclusion of the local objects
just described. Its left adjoint $b$ extends the inclusion $A\to C$
along Yoneda, so $b$ is left exact by Lemma~\ref{lem:free}.
Suppose $g:C\to E$ is cocontinuous, $E\in\Log$, and $g|_A$ is left
exact. Then $gb$ is the cocontinuous extension
of $g|_A$ and hence left exact by the same lemma. Since $r$ is a
right adjoint and $br\simeq\id$, the identity $g\simeq (gb)r$ proves
exactness of $g$. The converse follows from the choice of $A$.

It remains to check compactness for an arbitrary small presentation
$P=(A,R)$. Let $X$ be the complete Segal space of the target $E$. For each
mark $r\in R$ write $B_r$ for its cone or cocone shape
and $M_r(E)$ for the space of universal cones of that shape. Taking
cores in \eqref{eq:classifier} gives, naturally in $E$,
\begin{equation}\label{eq:models}
 \Map_{\D}(B_P,E)\simeq
 X[A]\times_{\prod_{r\in R} X[B_r]} \prod_{r\in R} M_r(E).
\end{equation}
The map from $X[A]$ restricts a diagram to its marked cones and
cocones. The other map includes the universal ones. We may add all the required
finite-limit shapes to the sketch of
Section~\ref{sec:marks}. This leaves the structures and their maps
unchanged, and the new coordinates likewise compute filtered colimits
at rank $\kappa$ pointwise. Consequently \eqref{eq:models} is a
$\kappa$-small limit of coordinates that preserve $\kappa$-filtered
colimits by Proposition~\ref{prop:sketch}. These colimits commute
with $\kappa$-small limits in spaces
\cite[Proposition 5.3.3.3]{HTT}, as required.
\end{proof}

\subsection{Recovering a category from its diagrams}
In a large category a small set of objects may already have too many
arrows between them. We therefore take small pieces of the simplicial
set, keeping only the arrows and higher simplices that we need.

\begin{proposition}\label{prop:union}
Every $C\in\D$ is a $\V$-small $\kappa$-filtered colimit of classifiers
of small presentations.
\end{proposition}
\begin{proof}
Fix a quasicategory representing $C$. Mark every universal cone of
the prescribed kinds, using a fixed set of shape representatives.
For limits use just terminal objects and pullback squares. Let $I$
be the poset of pairs $(A_i,R_i)$ ordered by inclusion, where $A_i$
is a $\kappa$-small simplicial subset of $C$ which is itself a
quasicategory and $R_i$ is a set of fewer than $\kappa$ marks
factoring through $A_i$. We choose a small subfamily even when
the set of all marks factoring through $A_i$ is large. The
inclusion $A_i\to C$ need not be fully faithful.

The poset $I$ is $\V$-small and $\kappa$-filtered. Starting with the union
of fewer than $\kappa$ pairs, adjoin a chosen filler in $C$ for each
inner horn in that union and iterate countably often. Regularity and $\omega<\kappa$
keep the result of size $<\kappa$. Applying this construction to a simplex or
to the image of a marked cone puts each in some pair. One may recode each
pair in $\U$.

We have $C=\bigcup_i A_i$. This is also a colimit of the associated
levelwise discrete simplicial spaces, since a filtered union of
sets computes the corresponding colimit of spaces. Mapping into the complete
Segal space of $E$ therefore turns
this union into a limit. For the two products in \eqref{eq:models},
write $R=\bigcup_i R_i$ for the discrete set of all marks and
$(Z_r)_{r\in R}$ for either family of spaces in that formula. In spaces over
$R$ the diagram of subsets $R_i\to R$
has colimit $\id_R$. Mapping into $\coprod_{r\in R} Z_r\to R$ gives
\[
 \prod_{r\in R} Z_r\simeq
 \lim_{i\in I^\op}\prod_{r\in R_i} Z_r .
\]
Pullbacks commute with these limits. A diagram on the union that
respects all the marks is exactly a structure-preserving functor
from $C$. At no point do we require these cones to be universal in $A_i$.
Consequently
\[
 \Map_{\D}(C,E)\simeq
 \lim_{i\in I^\op}\Mod_{(A_i,R_i)}(E)^\simeq
 \simeq \lim_{i\in I^\op}\Map_{\D}(B_{(A_i,R_i)},E).
\]
Restriction on models specifies the diagram of representing objects
coherently by Yoneda. This proves the assertion.
\end{proof}

\begin{proof}[Proof of the compact-object table and \eqref{eq:main}]
If $C$ is $\kappa$-compact, Proposition~\ref{prop:union} expresses
$\id_C$ up to a path as a composite
\[
 C\longrightarrow B_{(A_i,R_i)}\longrightarrow C
\]
at some stage $i$. The remaining issue is whether the size bound
on that stage passes to the retract.

A replete full idempotent-complete subcategory is closed under
retracts of this kind. Extend the retraction
and its homotopy to a coherent retraction diagram by
\cite[Corollary 4.4.5.7]{HTT}. Its restriction to the idempotent
on the larger object lies in the full subcategory, hence splits
there. Both splittings are splittings in the ambient category,
and uniqueness of splittings identifies the two retract objects
\cite[Proposition 4.4.5.12 and Corollary 4.4.5.14]{HTT}.
The indexing simplicial sets for these splittings are countable,
so changing universes does not change the argument.

For $\Lex$ forget to $\Cat$ and use the full subcategory $\cat_\U$.
For $\Coc$ and $\Log$ forget to $\Coc$ and use the full subcategory
$\PrL$. Both subcategories admit small limits, in the second case
by \cite[Proposition 5.5.3.13]{HTT}. This suffices for idempotent
completeness by duality. The retract is therefore small in the
first case and presentable relative to $\U$ in the other two.
In the logos case it already satisfies descent. This proves one
inclusion in each row. The converse follows from
Lemma~\ref{lem:smallpres}.

In each row $\D^\kappa$ is essentially $\V$-small by
$\kappa$-presentability and is closed under $\kappa$-small colimits
by \cite[Corollary 5.3.4.15]{HTT}. On a $\kappa$-filtered
presentation of $C$ by such objects, the restricted Yoneda presheaf
is the corresponding pointwise colimit of representables. Full
faithfulness follows by mapping out of these colimits, and every
such colimit of representables is realized since $\D$ has
$\V$-small colimits. The identification of this Ind-category with
the presheaves carrying $\kappa$-small colimits to limits gives
\eqref{eq:main} \cite[Corollary 5.3.5.4]{HTT}.

A left exact functor from $\one$ picks out a terminal object,
and a cocontinuous functor from $\one$ picks out an initial object.
Conversely, the constant diagrams at these objects give the required
limits and colimits. Thus $\one$ is initial in both $\Lex$ and $\Coc$.
The free logos on the empty category supplies the remaining initial
object.
\end{proof}

\section{Compactness below the universe cardinal}\label{sec:rank}

\subsection{Finite-limit presentations}\label{sec:finite}

A \emph{simplicial presentation} for $\Lex$ consists of a simplicial set $B$
with specified vertices to be made terminal and specified maps
$\Delta^1\times\Delta^1\to B$ to be made pullbacks. We count nondegenerate
simplices and marks when measuring its
size. For size $<\kappa$ it has a classifier
by Proposition~\ref{prop:class}, applied to the category presented by $B$
with the induced marks. Indeed inner horn filling produces a small
quasicategory, and restriction along this replacement preserves the
space of diagrams and the conditions on the specified cones. In particular a
finite presentation can present a
category with infinitely many inequivalent objects. In $Q\one$ the
finite powers of the generator are pairwise inequivalent, as one sees
by sending the generator to the two-point space.

\begin{proposition}\label{prop:lexsmall}
For every infinite regular $\mu\leq\kappa$, $\Lex$ is generated under
$\mu$-filtered colimits by classifiers of simplicial presentations of
size $<\mu$. Its $\mu$-compact objects are exactly their retracts.
\end{proposition}
\begin{proof}
The subtle case is $\mu=\omega$, since the nerve of the walking
isomorphism has infinitely many nondegenerate simplices. Nevertheless
complete Segal space coordinates commute with filtered colimits
of categories \cite[Example 2.5]{NU}. Indeed, a degreewise filtered colimit
of Segal spaces is Segal, since the
Segal conditions use finite limits. The equivalence edges are the
components of the edge space admitting an inverse and witnesses
for the two composites. These finite data, including paths between
their specified boundaries, occur at a common stage if they exist
in the colimit. Moreover, a filtered colimit of inclusions of
components is a monomorphism, since filtered colimits in spaces
preserve pullbacks. The finite witnesses identify its image with
all equivalence edges. Thus the completeness equivalence from
objects to equivalence edges persists. This avoids commuting
a filtered colimit with the entire limit indexed by the simplices
of the walking isomorphism.

For finite $B$ the space $X[B]$ is a finite limit of simplicial
coordinates. One attaches finitely many simplices along their boundaries, and these
pushouts of discrete simplicial spaces are homotopy pushouts levelwise
since the boundary inclusions are monomorphisms. The same holds for
the finite shapes in \eqref{eq:limtest}. Thus the proof of
Proposition~\ref{prop:sketch} computes ordinary filtered colimits
in $\Lex$ on all the marked coordinates as well
\cite[Example 2.8]{NU}.

For uncountable $\mu$, a $B$ of size $<\mu$ has a simplex category
with fewer than $\mu$ simplices in its nerve, so $X[B]$ commutes with
$\mu$-filtered colimits as well. Imposing fewer than $\mu$ marks is a
pullback using fewer than $\mu$ factors, as in Lemma~\ref{lem:smallpres}.
This proves compactness of the classifiers.

Mark all the terminal objects and pullbacks in a quasicategory
presenting the given object of $\Lex$. Take the poset of simplicial
subsets with a selection of these marks, of total size $<\mu$. Each chosen mark has
finite support. This poset is $\mu$-filtered, even at $\mu=\omega$,
because the subsets need not satisfy any horn-filling conditions.
Restrictions of marked diagrams determine the diagram of
classifiers by Yoneda, so the horn fillings used to construct an
individual classifier need not be chosen compatibly. The union
argument of Proposition~\ref{prop:union} and the identity
factorization for compact objects give both assertions.
\end{proof}

\subsection{Deleting coordinates from a product}
For a family $(x_i)_{i\in I}$ in a category $E$ with initial
object $0_E$, put
$\operatorname{supp}(x)=\{i\in I\mid x_i\not\simeq 0_E\}$.
If $I$ is small and $E$ has small coproducts, every family is a
coproduct of families supported on single coordinates. We can then
send each summand to the initial object at some stage of a filtered diagram without
ever deleting all the coordinates at any one stage.

\begin{lemma}[Deleting coordinates]\label{lem:deleting}
Let $I$ be a set of infinite regular cardinality $\mu<\kappa$ and let
$P=[I]^{<\mu}$ be ordered by inclusion. For $\D=\Coc$ or $\Log$ and
$E\in\D$, the diagram
\begin{equation}\label{eq:projection}
 J\longmapsto E^{I\setminus J},\qquad J\in P,
\end{equation}
with transition functors the projections, has colimit $\one$ in $\D$.
\end{lemma}
\begin{proof}
These powers are products in $\D$. To test the unique cocone to the
terminal category $\one$, fix $H\in\D$ and consider any coherent
cocone to $H$.
For each $J$ its component $f_J:E^{I\setminus J}\to H$ factors, up to
equivalence, through the projection dropping $i$ for every $i\notin J$.
Write $\iota_i x$ for the tuple with entry $x$ at $i$ and initial
objects elsewhere. We use these tuples only as objects of the
product. Insertion at one coordinate need not be left exact.
Dropping $i$ sends this tuple to the initial
tuple, so $f_J$ must send it to an initial object. As $\mu<\kappa$, the coproduct
\[
 (x_i)_{i\in I\setminus J}
    \simeq\coprod_{i\in I\setminus J}\iota_i x_i
\]
is small. It follows that $f_J$ takes every tuple to an initial object.

In $\Coc$ the functor constant at $0_H$ is cocontinuous and
pointwise initial. Its component in the functor core is therefore
contractible. Restriction preserves these components. Their limit
includes into the space of cocones by a monomorphism, since limits
preserve monomorphisms of spaces. Over any cocone the fiber is a
limit of contractible spaces by the preceding calculation.
Thus the cocone space is contractible, as is $\Map_{\Coc}(\one,H)$.

In $\Log$, preservation of terminal objects forces $0_H\simeq 1_H$.
Descent for the empty colimit gives $H_{/0_H}\simeq\one$, so
$H\simeq H_{/1_H}\simeq\one$. The cocone space and
$\Map_{\Log}(\one,H)$ are both empty unless $H\simeq\one$, and both
contractible in that case.
\end{proof}

\begin{theorem}[Small ranks for cocomplete structures]\label{thm:lower}
For $\D=\Coc$ or $\Log$ and any infinite regular $\mu<\kappa$,
an object $A$ of $\D$ is $\mu$-compact if and only if it is initial.
In fact, it suffices that $\pi_0\Map_\D(A,-)$ preserve the two
colimits in Lemma~\ref{lem:deleting} obtained by taking $E=A$
and $E$ initial, for one fixed $I$ of cardinality $\mu$.
\end{theorem}
\begin{proof}
The poset $P$ of Lemma~\ref{lem:deleting} is $\mu$-filtered by
regularity. Put $M_E=\Map_\D(A,E)$. Compactness would give
\begin{equation}\label{eq:power}
 \colim_{J\in P} M_E^{I\setminus J}
 \simeq \Map_{\D}(A,\one)\simeq * .
\end{equation}
We use only the bijection on components in \eqref{eq:power}
for the two indicated targets. Let $O$ be initial. Taking $E=O$ gives a map $u:A\to O$,
since a component of the colimit comes from some stage and every
$I\setminus J$ is nonempty. Write $v:O\to A$ for the unique map
up to contractible choice.

Take $E=A$. The constant tuples with entries $\id_A$ and $vu$
give the same component of the colimit. The functor $\pi_0$ carries
colimits of spaces to colimits of sets, and $P$ is filtered.
Hence the two tuples lie in the same component at some stage $J$.
Evaluation at any surviving coordinate gives $\id_A\simeq vu$.
No compatible choice of coordinates is needed. Also $uv\simeq\id_O$,
so $A\simeq O$. Conversely an initial object is $\mu$-compact since
filtered indexing categories are weakly contractible.
\end{proof}

The strict inequality $\mu<\kappa$ is used in forming the coproduct
of all single-coordinate terms. At $\mu=\kappa$ the projections
still exist, but that coproduct is no longer among the operations
a cocontinuous functor must preserve.

Neither $\Coc$ nor $\Log$ is generated under filtered colimits by its
initial object. For example $\Spc_\U$ is noninitial in $\Coc$, and
$\one$ is noninitial in $\Log$. This proves the assertion on minimal
ranks in Theorem~\ref{thm:main}. The proof also applies inside
$\PrL$ and $\Gr$ when testing on $\U$-small $\mu$-filtered diagrams
with mapping spaces in $\Spc_\V$. Indeed $P$ is small by
inaccessibility, the products remain presentable, and the colimit
$\one$ belongs to both full subcategories. Again only the initial
object passes the test.

\begin{corollary}\label{cor:rank}
For each of the three vertices and any regular $\nu\geq\kappa$ in $\V$,
the $\nu$-compact objects are obtained from the class $\D^\kappa$ in
Theorem~\ref{thm:main} by $\nu$-small colimits and retracts.
\end{corollary}
\begin{proof}
A $\kappa$-compact object is $\nu$-compact, and the indicated
operations preserve $\nu$-compactness. Conversely, express an object
as a colimit of $\kappa$-compact objects by Proposition~\ref{prop:union}.
The indexing simplicial set is the $\nu$-filtered union of its
$\nu$-small simplicial subsets. For such a union $I=\bigcup L$, restriction
identifies $\Fun(I,\D)$ with $\lim_L\Fun(L,\D)$, with arrows in the
limit indexed by reverse inclusion. Indeed apply the discrete simplicial
space argument of Proposition~\ref{prop:union} to
$\Delta^n\times I=\bigcup_L\Delta^n\times L$ in an auxiliary universe.
In particular, if $G:I\to\D$ is the presenting diagram,
mapping to the constant diagram at $E$ gives
\[
 \Map_\D(\colim_I G,E)
    \simeq\lim_{L}\Map_\D(\colim_L G|_L,E).
\]
Thus the original object is the $\nu$-filtered colimit of the
partial colimits. If it is $\nu$-compact, its identity factors
through one of them.
\end{proof}

\section{Descent in a split realization}\label{sec:split}

To apply Barr--Beck, consider a simplicial object $X_\bullet$
in one of our structured categories with a split augmentation
$q:X_0\to D$ on underlying categories
\cite[Definition 4.7.2.2]{HA}. The splitting gives a section of
$q$, but applying the section to a diagram need preserve neither
a colimit nor a pullback. We first show that $q$ preserves the
required operations. To transfer descent we will lift just the
diagram and impose the relations separately.

For example, take the \v{C}ech nerve of the first projection
$\Spc_\U^2\to\Spc_\U$. Inserting the section
$X\mapsto(X,\tau_{\leq 0}X)$ supplies a splitting. The second
component takes a space to its discrete space of components.
It sends the pullback $*\times_{S^1}*\simeq\mathbb Z$ to
$\mathbb Z$, whereas the pullback after truncation is a point.
It also sends the pushout $*\amalg_{S^0}*\simeq S^1$ to a point,
whereas the pushout after truncation is still a circle.

\subsection{Universal cones}

\begin{lemma}[Transport of a universal cone]\label{lem:split}
Fix a small shape $K$. Let $X_\bullet$ be a simplicial diagram of
large categories admitting $K$-colimits, with transition functors
preserving them. Suppose its underlying
diagram has a split augmentation to $D$ in $\Cat$. Then $D$ admits
$K$-colimits and $q:X_0\to D$ preserves them. The dual assertion holds
for limits.
\end{lemma}
\begin{proof}
Denote the extra degeneracies in the first two degrees by
$s:D\to X_0$ and $u:X_0\to X_1$. With the appropriate numbering of
faces, the split identities supply coherent equivalences
\begin{equation}\label{eq:split}
 qs\simeq\id,\quad d_0u\simeq\id,\quad d_1u\simeq sq,\quad
 qd_0\simeq qd_1 .
\end{equation}
Fix $H:K\to X_0$ and a colimit cocone $\ell$ on $H$.
The cocone $u\ell$ need not be colimiting. Choose a colimit cocone
$M$ on $uH$ and the comparison
$\theta:M\to u\ell$. Applying $d_0$ turns $\theta$ into an equivalence
between initial cocones. Indeed $d_0$ preserves $K$-colimits and
$d_0u\ell\simeq\ell$. Consequently $qd_0\theta$ is invertible.
Naturality of $qd_0\simeq qd_1$ gives invertibility of $qd_1\theta$
in the category of all cocones. Since the comparison is over
the identity on its base, it is invertible in the fiber as well.
Let
\[
 v=d_1\theta:d_1M\longrightarrow sq\ell .
\]
This is a map of cocones on $sqH$, with initial source and $qv$
invertible. We transport along \eqref{eq:split} in all the cocone
categories.

For a diagram $G$, let $\Map_{G/}$ denote mapping spaces in the
category of cocones on $G$. Write $\delta:qs\simeq\id$. For any
cocone $c$ on $qH$ there are maps
\[
 \Map_{qH/}(q\ell,c)
 \xrightarrow{\ i\ }\Map_{sqH/}(d_1M,sc)
 \xrightarrow{\ r\ }\Map_{qH/}(q\ell,c)
\]
given by
\[
 i(f)=s(f)\circ v,\qquad
 r(g)=\delta_c\circ q(g)\circ(qv)^{-1}\circ\delta_{q\ell}^{-1}.
\]
In the second formula we transport along $\delta_{qH}$ on the
base. The composite sends $f$ to
$\delta_c\circ qs(f)\circ\delta_{q\ell}^{-1}$, homotopic to $f$
on the entire mapping space by naturality. Since $d_1M$ is initial,
the middle space is contractible. Its homotopy retract is therefore
contractible, proving that $q\ell$ is initial. Every diagram in $D$
lifts along $s$, so this also gives existence. Apply the argument
to opposite categories for limits.
\end{proof}

\subsection{The two implications of descent}

\begin{lemma}[Transfer of descent]\label{lem:descq}
Suppose $D$ admits finite limits and small colimits. It is a
logos if and only if every small prism $p:A\to D$, with
$A=\Delta^1\times K^{\triangleright}$, extends along
$j:A\to\Spc[A]$ to a functor preserving finite limits and small
colimits.

In particular, let $E$ be a logos and $q:E\to D$ a functor
preserving both structures. Then $D$ is a logos if all small
prisms lift along $q$ up to equivalence. A section of $q$ in
$\Cat$ suffices.
\end{lemma}
\begin{proof}
We use $A$ also for the small category presented by the prism
shape. If $D$ is a logos, the extension exists by freeness of
$QA$ and Lemma~\ref{lem:free}. Under the lifting hypothesis, a
lift to $E$ extends for the same reason to a logos morphism
$F:\Spc[A]\to E$. Then $qF$ is the required extension to $D$.
A section gives such lifts, even if it destroys pullback squares.

It remains to deduce descent from the extension property.
Fix $p$ and an extension $G:\Spc[A]\to D$. We express the
two descent rules of \cite[Section 5.2]{Mar} as inclusions of
congruences that we can use before establishing descent in $D$.

In the free logos $\Spc[A]$, form the comparison maps of
\eqref{eq:comp} for the generic prism. Let $R_0$ consist of the
target colimit comparison and the pullback comparisons over the
edges of $K$. Write $a$ for the source colimit comparison and $B$
for the set of pullback comparisons over the cone edges. These sets
are small, since $K$ is small. We claim that
\begin{equation}\label{eq:implications}
 B\subseteq (R_0\cup\{a\})^c,\qquad
 a\in (R_0\cup B)^c .
\end{equation}

For the first inclusion take the quotient \eqref{eq:quotient} by
$(R_0\cup\{a\})^c$. Both cocones in the quotient are colimiting
and the transformation is cartesian on $K$. The quotient is a
Grothendieck logos, so Lemma~\ref{lem:prism} makes the remaining
squares pullbacks. The quotient functor therefore inverts $B$, which
proves the inclusion since its kernel is exactly the indicated
congruence. In the quotient by $(R_0\cup B)^c$ the target is
colimiting and the transformation is cartesian everywhere. The
opposite implication of Lemma~\ref{lem:prism} makes the source
colimiting, proving the second assertion.

Since $G$ preserves finite limits and small colimits, it carries
each generic comparison to the corresponding comparison for $p$,
up to the canonical equivalence. This uses the extension of the whole
prism, including its squares. If $p$ satisfies the hypotheses of
Lemma~\ref{lem:prism}, then $R_0\subseteq\ker G$. By
Remark~\ref{rem:slide} this kernel is a congruence. Hence
\eqref{eq:implications} gives
\[
 a\in\ker G\quad\Longleftrightarrow\quad B\subseteq\ker G.
\]
These are precisely the two conditions in \eqref{eq:prism} for $p$.
This proves descent in $D$, including the case $K=\varnothing$.
\end{proof}

\subsection{Monadicity}

\begin{proof}[Proof of Theorem~\ref{thm:beck}]
First consider any of the three forgetful functors to $\Cat$. A split
augmented simplicial diagram in the base realizes to its augmentation
object, and this realization is absolute
\cite[Remarks 4.7.2.3 and 4.7.2.4]{HA}. Thus, for a simplicial object
$X_\bullet$ in the structured category admitting an underlying splitting,
choose one with target $D$.
Apply Lemma~\ref{lem:split} to each required
shape. In the geometric case apply Lemma~\ref{lem:descq} to the resulting
$q$. Thus $D$ carries the required structure, $q$ preserves it, and all
augmentation maps preserve it since they factor through $q$ using faces.
The whole augmentation, including its higher simplices, now lifts.
Indeed these structured subcategories are specified by objects
and unions of components of morphism spaces closed under composition.
The extra degeneracies are not part of the augmentation to be lifted.

The resulting cocone is colimiting in the structured category. For a
structured target $Y$, a functor $h:D\to Y$ preserves the
required operations if and only if $hq$ does.
For the reverse direction lift the diagram along $s$, choose a
universal cone in $X_0$ and use its image under $q$ to compute
the universal cone in $D$. Consequently the equivalence
\[
 \Map_{\Cat}(D,Y)\simeqar
 \lim_{[n]\in\Delta}\Map_{\Cat}(X_n,Y)
\]
restricts to the structure-preserving components. Indeed the
inclusions on the right are unions of components, so their limit
is a monomorphism of spaces. Its fiber at a compatible family is
nonempty exactly when the degree-zero map preserves structure,
since every other component is obtained by restriction along a map
to $X_0$. This is the condition just established on the left.

This verifies the split-realization condition of Barr--Beck
\cite[Theorem 4.7.3.5]{HA}. Together with the left adjoints and
conservativity established in Section~\ref{sec:marks}, it proves
monadicity of $U_l$, $U_c$ and $U$. For $i=l,c$ we have $U=U_iV_i$,
where $U_i$ is conservative and $V_i$ admits a left adjoint.
Monadicity of $U$ therefore implies monadicity of $V_i$
\cite[Proposition 4.7.3.22]{HA}. Each induced monad preserves
$\kappa$-filtered colimits since both functors in its defining
composite do.

Write $\Sym$ for the left adjoint of $V_c$. Theorem~\ref{thm:main}
shows that $V_c$ preserves $\kappa$-compact objects. The functor $\Sym$ does
so because $V_c$ preserves $\kappa$-filtered
colimits. Thus the adjunction restricts to $\PrL$ and $\Gr$.
Consider a simplicial object in $\Gr$ whose image in $\PrL$ is
split. Its realization computed in $\Log$ stays $\kappa$-compact,
since $N\Delta^\op$ is countable. Fullness gives the universal
property in $\Gr$. The splitting is still a splitting after
inclusion into $\Coc$. Monadicity of $V_c$ therefore ensures that
the image cocone is colimiting in $\Coc$. Its vertex is compact, so the same
cocone is colimiting in $\PrL$. Conservativity persists, and
Barr--Beck applies again. This restriction uses only
$\kappa$-small colimits in the compact subcategories.
\end{proof}

\section{Free functors and relative theories}\label{sec:theories}

\subsection{Free completion and the symmetric logos}

Write $Q\dashv U_l$, $P\dashv U_c$, $H\dashv V_l$ and
$\Sym\dashv V_c$. $P$ now denotes free cocompletion. For an arbitrary
large category $A$, one can form $P A$ inside $\vP(A)$ by closing the
representables under small colimits. This closure has a $\V$-small
model because $\lambda$ is inaccessible. At each stage take a
$\V$-small model of the preceding closure and adjoin representatives
for its small colimits. There are fewer than $\lambda$ diagrams
to consider up to equivalence, and every small
diagram in the union at stage $\kappa$ occurs at an earlier stage by
regularity of $\kappa$. Its universal property follows from
\cite[Proposition 5.3.6.2]{HTT}. When $A$ is small, this construction
gives $PA\simeq\hP(A)$.

\begin{proposition}\label{prop:sym}
Let $F$ be left adjoint to $U$. There are natural equivalences
\begin{equation}\label{eq:free}
 V_cH\simeq P U_l,\qquad F\simeq HQ\simeq\Sym P,\qquad
 UF\simeq U_cP\,U_lQ .
\end{equation}
If $C\in\PrL$ is presented as $\Ind_\tau^\U(A)$ for an infinite
regular $\tau<\kappa$, with $A$ small and admitting $\tau$-small colimits, then
\begin{equation}\label{eq:sym}
 \Sym(C)\simeq \hP(QA)//R_\tau^c,
 \qquad
 R_\tau=\left\{\colim_k j(a_k)\to j(a_*)\right\}.
\end{equation}
Here $j:A\to QA\to\hP(QA)$, and the set ranges over representatives of
all $\tau$-small colimit cocones in $A$. The functor $\Sym$ on all of
$\Coc$ is determined by \eqref{eq:sym} and $\kappa$-filtered colimits.
\end{proposition}
\begin{proof}
The unit $A\to V_lHA$, after forgetting to $\Cat$ and
transposing across $P\dashv U_c$, gives $PU_lA\to V_cHA$. On small
left exact categories it is an equivalence by Lemma~\ref{lem:free}.
Both sides preserve $\kappa$-filtered colimits, and small finitely
complete categories generate $\Lex$ under these colimits by
Theorem~\ref{thm:main}. This proves the first equivalence.
The other two follow by composing adjunctions and using the first one.
The last formula in \eqref{eq:free} identifies underlying endofunctors.
The monad structure is the one supplied by the free-forgetful adjunction.

For \eqref{eq:sym}, a logos map from the indicated quotient to any
$E\in\Log$ corresponds to
a functor from $A$ to $E$ preserving the marked colimits by
Proposition~\ref{prop:class}. Equation \eqref{eq:induniv} identifies
these with the cocontinuous functors $C\to V_cE$. The universal property proves
independence of the presentation. Finally $\Sym$ is a left adjoint
and $\Coc\simeq\Ind_\kappa^\V(\PrL)$.
\end{proof}

On compact objects we recover the symmetric topos construction of
Lehner \cite[Theorem 18.33]{Lehner} and Abell\'an and Blom
\cite[Definition 11.1 and Proposition 11.4]{AB}.
In particular Theorem~\ref{thm:beck} gives
\[
  (\mathsf{Topos}_{\oo,\U})^\op\simeq\Gr
     \simeq\Alg_{\,V_c\Sym|_{\PrL}}(\PrL).
\]
This is the monadicity asked about by Campion \cite{Campion} and
proved in \cite[Theorem B]{AB}. The ordinary categorical antecedent
is the symmetric topos of Bunge and Carboni \cite{BC}.
The other leg $V_l$ does not carry compact objects to compact
objects. For example, $\Spc_\U$ is initial in $\Log$, but its
underlying category is not small.

\subsection{The adjunction on a logos}
Write $\eta_C$ for the unit of $\Sym\dashv V_c$ at $C\in\Coc$
and $\epsilon_E$ for the counit at $E\in\Log$. When working with
underlying categories we abbreviate $\eta_{V_c E}$ to $\eta_E$
and $V_c\epsilon_E$ to $\epsilon_E$.
The triangle identity already gives $\epsilon_E\eta_E\simeq\id_E$.
We ask what this composite tells us about maps out of $\eta_E x$.

\begin{proposition}\label{prop:adj}
A cocomplete category $C\in\Coc$ is a logos if and only if
$\eta_C:C\to\Sym(C)$ is fully faithful and has a right adjoint
that preserves small colimits. For each $E\in\Log$ the underlying
functors satisfy
\[
 \eta_E:E\rightleftarrows\Sym(E):\epsilon_E,\qquad
 \eta_E\dashv\epsilon_E,\qquad \epsilon_E\eta_E\simeq\id_E .
\]
In particular, for $T=V_c\Sym$ and any $C\in\Coc$,
$\eta_{TC}\dashv\mu_C$, where $\mu$ is the multiplication of $T$.
\end{proposition}
\begin{proof}
First suppose $\eta_C$ is fully faithful with cocontinuous right
adjoint $r$. Then $r\eta_C\simeq\id_C$. For any finite diagram
$d:K\to C$ we have, naturally in $x$,
\[
 \Map_C(x,r(\lim_K\eta_C d))
 \simeq\lim_{k\in K}\Map_{\Sym(C)}(\eta_C x,\eta_C d_k)
 \simeq\lim_{k\in K}\Map_C(x,d_k).
\]
Thus $C$ has finite limits. The functor $r$ preserves them as a
right adjoint and has a section on underlying categories.
Lemma~\ref{lem:descq} applied to $r$ proves descent in $C$.

Conversely let $E$ be a logos. Its counit $\epsilon_E$ preserves
small colimits, and the triangle equivalence will give full
faithfulness once we know the adjunction. We prove that the canonical map
\begin{equation}\label{eq:adjtest}
 \Map_{\Sym(E)}(\eta_E x,Z)\longrightarrow\Map_E(x,\epsilon_E Z)
\end{equation}
induced by $\epsilon_E$ and the triangle equivalence is invertible.
It is natural on $E^\op\times\Sym(E)$ by construction, so it
suffices to test the comparison on pairs of objects.
First take $E\in\Gr$, the case of \cite[Proposition 11.6]{AB}.
Choose $A=E^\tau$ up to equivalence as in
Lemma~\ref{lem:smallpres}, closed under finite limits. Let
$i:A\into QA$ be the fully faithful unit, $L:\hP(QA)\to\Sym(E)$ the
quotient in \eqref{eq:sym}, $r$ its right adjoint, and
$b:\hP(A)\to E$ the left exact reflector. Here $i^*$ denotes restriction of
presheaves.
Both $\epsilon_E L$ and $b i^*$ preserve finite limits and small
colimits. For $i^*$ this follows from pointwise computation, and
for $b$ it follows from Lemma~\ref{lem:smallpres}. They agree on
$y i(A)$ by the triangle equivalence and full faithfulness of $i$.
Freeness gives a comparison $\epsilon_E L\simeq b i^*$ extending that
identification.

For $Z\in\Sym(E)$ the restriction $i^* r Z$ sends $\tau$-small colimits
of $A$ to limits because $rZ$ is local for $R_\tau$. Hence it already
belongs to $\Ind_\tau^\U(A)$. For $a\in A$, the two sides
of \eqref{eq:adjtest} are thus the endpoints of the composite
\[
 \Map_{\hP(QA)}(y i a,rZ)
 \longrightarrow \Map_{\hP(A)}(ya,i^*rZ)
 \longrightarrow \Map_E(a,b i^*rZ).
\]
The first map is an equivalence by Yoneda. The second is an
equivalence because both presheaves are local.
Here $\eta_E a\simeq L y i a$ by the representing property of
\eqref{eq:sym}. To identify the composite with
\eqref{eq:adjtest}, let $h:y i a\to rZ$ be the adjunct of
$\bar h:\eta_E a\to Z$. Then $\bar h$ is $Lh$ followed by the
counit $LrZ\simeq Z$. Naturality of $\epsilon_E L\simeq b i^*$
on $h$, with the specified triangle identification at $y i a$,
identifies $\epsilon_E\bar h$ with $b i^* h$ under the target
equivalence $b i^* rZ\simeq\epsilon_E Z$. This argument is
natural on the whole mapping space. Both sides of
\eqref{eq:adjtest} take small colimits in $x$ to limits, since
$\eta_E$ is cocontinuous. The objects of $A$ generate $E$ under
small colimits, which proves the claim for all $x$.

For general $E$, take a $\kappa$-filtered presentation
$E\simeq\colim_j E_j$ in $\Log$ with $E_j\in\Gr$. Both $U$ and
$U\Sym V_c$ preserve this colimit. To pass the comparison to the
colimit while allowing both variables to vary, keep track of all
arrows at once.
For functors $l:B\to D$, $e:D\to B$ with $el\simeq\id$, the test
\eqref{eq:adjtest} is the equivalence of spaces over $B^\simeq
\times D^\simeq$ comparing arrows $l x\to z$ and $x\to e z$.
Writing $W=B^\simeq\times D^\simeq$, the two total spaces are
\[
 W\times_{D^\simeq\times D^\simeq}\Fun([1],D)^\simeq,\qquad
 W\times_{B^\simeq\times B^\simeq}\Fun([1],B)^\simeq,
\]
with base maps $(l,\id)$ and $(\id,e)$ respectively. These finite
limits of cores and arrow cores commute with
$\kappa$-filtered colimits by Section~\ref{sec:marks}. The comparisons
are natural along the structural maps by naturality of the unit,
counit and triangle. Their colimit is the comparison for $E$, hence an equivalence.
Taking its fibers gives \eqref{eq:adjtest}. Finally take $E=\Sym C$
and use $\mu_C=V_c\epsilon_{\Sym C}$.
\end{proof}

The recognition criterion extends \cite[Proposition 11.6]{AB}
to all of $\Coc$. The adjunction is one of underlying functors,
with the orientation of oplax idempotence on $\PrL$
\cite[Theorem B]{AB}.

The reverse adjunction $\mu_C\dashv\eta_{TC}$ fails for every
$C\in\Coc$. Indeed, for any logos $E$ the functor
$E\to\Spc_\U$ constant at the empty space preserves small colimits.
By adjunction there is a logos morphism $g:\Sym(E)\to\Spc_\U$
with $g\eta_E$ constant at the empty space. Since $g$ preserves
terminal objects, $\eta_E(1_E)$ cannot be terminal. Taking
$E=\Sym(C)$ shows that $\eta_{TC}$ cannot be a right adjoint.
Already $C=\one$ gives the obstruction in $\PrL$ relevant to
\cite{Campion}. Here $T\one\simeq\Spc_\U$ and
$\eta_{\Spc_\U}(*)$ is the generic object of the free logos
$\Spc[\one]$ by Proposition~\ref{prop:sym}.

There is also a test for morphisms, extending
\cite[Lemma 11.7]{AB}. A cocontinuous functor $f:E\to D$ between
logoi is left exact if and only if there is a natural equivalence
of underlying functors
\[
 f\epsilon_E\simeq\epsilon_D\,\Sym(f).
\]
Necessity is naturality of the counit. Conversely the right side
is left exact, so $f\epsilon_E$ preserves finite limits. For a
finite diagram $d$ in $E$, take a limit cone on $\eta_E d$
in $\Sym(E)$. Its image under $\epsilon_E$ is a limit cone on $d$
by the triangle identity and left exactness. Its image under
$f\epsilon_E$ is a limit cone on $fd$. Thus $f$ preserves this
limit.

\subsection{The arities over each base}

Let $R:\D\to\B$ be any of the five functors of
Theorem~\ref{thm:beck}, with left adjoint $L$, and write $M=RL$.
Choose a $\V$-small skeleton $\A$ of $\B^\kappa$. For $\B=\Cat$ we may take a
$\V$-small representative of $\cat_\U$. Indeed small categories are compact at
this rank by the complete Segal space calculation, and every large category
is a $\kappa$-filtered union of small
simplicial subsets which are quasicategories, as in
Proposition~\ref{prop:union}. A compact object at this rank is
a retract of one of them, hence small by the same splitting
argument as in Section~\ref{sec:ind}. For the other bases use the table in
Theorem~\ref{thm:main}.

\begin{corollary}[Relative nerve]\label{cor:nerve}
Let $\Theta_R$ be a $\V$-small representative of the full essential
image in $\D$ of $L|_{\A}$. Then
\[
 \Map_{\Theta_R}(La,Lb)\simeq\Map_\B(a,Mb),
 \qquad
 \D\simeq \B\times_{\vP(\A)}\vP(\Theta_R).
\]
The two maps to $\vP(\A)$ are restricted Yoneda and restriction
along $\A\to\Theta_R$. The projection to $\B$ is $R$.
\end{corollary}
\begin{proof}
The first equivalence follows from $L\dashv R$. Under monadicity the image of
$L|_\A$ is the restricted Kleisli category. The monad is
$\kappa$-accessible on a $\kappa$-presentable base, and $\A$ is
dense by the Ind description. More explicitly, for $B\in\B$ the
category $\A_{/B}$ is $\kappa$-filtered, since $\A$ is closed under
$\kappa$-small colimits. Its canonical diagram has colimit $B$.
Both $M$ and restricted Yoneda preserve $\kappa$-filtered colimits.
Thus the monad has arities in $\A$ and is
$\A$-nervous in the terminology of Henry and Meadows
\cite[Theorem 6.7 and the proof of Corollary 6.8]{HM}. This is
precisely the pullback assertion. An object $X\in\D$ goes to $RX$ together
with the presheaf $La\mapsto\Map_\D(La,X)$, whose restriction
identifies with $\Map_\B(-,RX)|_\A$ by adjunction. All these
presheaves take values in $\V$-spaces. In particular the theory
does not require $M$ to take each arity to an arity.
\end{proof}

The difference from \eqref{eq:main} is the choice of tests. There
we used all compact objects of $\D$. Here we use the free objects
on compact objects of the base and retain the underlying object
in $\B$.

\subsection{Noninvertible natural transformations}\label{sec:powers}

For each vertex $\D$, the category $E^{[n]}=\Fun([n],E)$ is an object
of $\D$ whenever $E$ is. Limits and colimits are pointwise
\cite[Proposition 7.1.8.2]{Ker}, and the prism criterion is pointwise.
It follows that
\begin{equation}\label{eq:rezk}
 N_{\mathrm{Rezk}}\Fun_\D(C,E)_n
 \simeq \Map_\D(C,E^{[n]}).
\end{equation}
Indeed, degree $n$ of the complete Segal nerve on the left is the
core of $\Fun([n],\Fun_\D(C,E))$. Interchanging the variables
identifies this with the core of the full subcategory of
$\Fun(C,E^{[n]})$ whose vertex evaluations preserve structure.
Pointwise computation identifies that condition with preservation
by the functor into $E^{[n]}$. Its edges can be arbitrary natural
transformations. This identification commutes with every simplicial
operator. The powers by $[n]$ preserve $\kappa$-filtered
colimits since their underlying simplicial coordinates are
$X[\Delta^m\times\Delta^n]$. The forgetful functors preserve these
powers. Applying the mapping-space adjunction at
$E^{[n]}$ naturally in $[n]$ therefore gives
\[
 \Fun_{\D}(LB,E)\simeq\Fun_{\B}(B,RE).
\]
In particular $C$ is $\kappa$-compact precisely when
$\Fun_\D(C,-)$ preserves $\kappa$-filtered colimits. In one
direction apply \eqref{eq:rezk} in every degree. In the other take
degree zero, using that complete Segal space coordinates preserve
filtered colimits. The same reasoning works for $\Lex$ at every
infinite regular rank by Section~\ref{sec:finite}. For $\Coc$ and
$\Log$ below $\kappa$, degree zero already forces $C$ to be initial
by Theorem~\ref{thm:lower}. For initial $C$ the right side of
\eqref{eq:rezk} is contractible in every degree, so
$\Fun_\D(C,-)$ is constant at the terminal category up to equivalence.

\subsection{The five preservation ranks}\label{sec:five}

The rank of a monad depends on its base. Over $\Coc$ the small
colimits are already present. Forgetting from $\Log$ to this base
behaves quite differently from forgetting to $\Lex$.

\begin{proposition}\label{prop:five}
Let $R$ be a forgetful functor in Theorem~\ref{thm:beck} and $L$ its
left adjoint. The least infinite regular $\mu$ for which $R$ preserves
$\V$-small $\mu$-filtered colimits is also the least such $\mu$ for $RL$.
The values are
\[
\begin{array}{c|ccccc}
 R & U_l & U_c & U & V_l & V_c\\ \hline
 RL & U_l Q & U_c P & UF & V_l H & V_c\Sym\\
 \mu & \omega & \kappa & \kappa & \kappa & \omega .
\end{array}
\]
\end{proposition}

\begin{proof}
Any preservation bound for $R$ holds for $RL$, since $L$ preserves
colimits. The bound $\kappa$ is available in every case, and $U_l$
preserves filtered colimits by Section~\ref{sec:finite}.

\emph{The base $\Coc$.}
First consider a small filtered diagram of Grothendieck logoi.
Passing to right adjoints turns its colimit in $\Gr$ into a limit
in $\mathsf{RTop}_{\U}$, and its colimit in $\PrL$ into a limit
in $\mathsf{Pr}^{R}_{\U}$
\cite[Corollaries 6.3.1.8 and 5.5.3.4]{HTT}.
Both limits are computed on underlying categories by
\cite[Theorems 6.3.3.1 and 5.5.3.18]{HTT}. The comparison in
$\mathsf{Pr}^{R}_{\U}$ is therefore an equivalence, since the
inclusion into $\Cat$ reflects equivalences. Thus $\Gr\to\PrL$
preserves this colimit. By Theorem~\ref{thm:main} the subcategories of
$\kappa$-compact objects are closed under small colimits in the large ones.
Consequently the comparison for $V_c$ is invertible on this diagram.

Fix a small filtered index category $I$. To pass to diagrams of
arbitrary logoi, we must approximate the maps as well as the objects.
In $\Fun(I,\Log)$ consider the diagrams
\[
 i_!A:j\longmapsto \Map_I(i,j)\otimes A,\qquad
 i\in I,\quad A\in\Gr ,
\]
where the tensor is the colimit of the constant diagram at $A$
indexed by the indicated space. This is left Kan extension from
the vertex $i$, so mapping out of $i_!A$ is evaluation at $i$
followed by $\Map_{\Log}(A,-)$. These diagrams are $\kappa$-compact,
detect equivalences jointly by \eqref{eq:main}, and have
$\kappa$-compact values since $I$ is small.

Let $\mathcal G$ be the full subcategory generated by the $i_!A$
under $\kappa$-small colimits. It is essentially $\V$-small.
Indeed, starting with representatives, $\kappa$ stages suffice
by regularity, and each stage is essentially $\V$-small by
inaccessibility of $\lambda$. Its objects remain $\kappa$-compact
both as diagrams and at each vertex. For $X:I\to\Log$, the category
$\mathcal G_{/X}$ is $\kappa$-filtered, since it admits
$\kappa$-small colimits. It is essentially $\V$-small since it is
the category of elements of the presheaf of $\V$-spaces
$G\mapsto\Map(G,X)$ on $\mathcal G$. The comparison
\[
 \colim_{(G\to X)\in\mathcal G_{/X}} G\longrightarrow X
\]
is an equivalence. Indeed, mapping out of any $i_!A$ commutes with
this colimit. For $Q=i_!A$ the resulting map
\[
 \colim_{(G\to X)\in\mathcal G_{/X}}\Map_{\mathcal G}(Q,G)
 \longrightarrow\Map_{\Fun(I,\Log)}(Q,X)
\]
is the Yoneda decomposition of $\Map(-,X)|_{\mathcal G}$ evaluated
at $Q$ \cite[Lemma 5.1.5.3]{HTT}. Now both functors in the comparison
\[
 \colim_I V_c X \longrightarrow V_c\bigl(\colim_I X\bigr)
\]
preserve $\kappa$-filtered colimits of diagrams. The compact case
therefore proves the assertion for $X$.

Finally a $\V$-small filtered category admits a cofinal functor
from a $\V$-small filtered poset \cite[Proposition 5.3.1.16]{HTT}.
Such a poset is the $\kappa$-filtered union of its small directed
subposets. Indeed any small subset can be enlarged by adjoining
upper bounds for finite subsets, including the empty subset, and
iterating countably often. Each small directed subposet carries the induced order, and every
finite chain occurs in one of them. The union argument of
Corollary~\ref{cor:rank} writes the colimit as the $\kappa$-filtered
colimit of these small filtered colimits. Since $V_c$ preserves
both steps, it preserves all $\V$-small filtered colimits.

\emph{The three lower bounds.}
Return to the family of spaces at the start of the paper. Let $I$
have infinite regular cardinality $\mu<\kappa$ and regard it as
the union of the subsets $J\in[I]^{<\mu}$. This diagram of discrete
categories is $\mu$-filtered. The comparison in $\Cat$
\[
 \colim_J U_c P J\longrightarrow U_c P I
          \simeq \Spc_\U^I
\]
misses the constant point family. Extension along $J\subseteq I$
is empty off $J$, and every object of a filtered colimit of categories
comes from a stage.

For the free logos consider $Z=\coprod_{i\in I}j(i)$ in $\Spc[I]$.
Fix $J$ and choose $i\notin J$. One assignment sends all the generators
to the empty space, and a second sends just the $i$th generator to a
point. The resulting logos morphisms to $\Spc_\U$ agree up to
equivalence on $\Spc[J]$, but their values on $Z$ are $\varnothing$
and $*$. Hence $Z$ comes from no stage. This proves the lower bound
for $UF$. Since $UF\simeq U_l(V_lH)Q$ and both $Q$ and $U_l$
preserve filtered colimits, it proves the bound for $V_lH$ as well.
\end{proof}

In particular the monad $V_c\Sym$ preserves filtered colimits even
though its base and its category of algebras both have least
accessibility rank $\kappa$. The deleted coordinates in
Lemma~\ref{lem:deleting} obstruct small compact generators in both
categories. They impose no such bound on the relative monad.

\end{document}